\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.18in,includehead]{geometry}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage{url}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Horizontal ranks in pallet loading},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}

\allowdisplaybreaks[2]
\newcommand{\hor}{\mathsf H}
\newcommand{\ver}{\mathsf V}
\newcommand{\early}{\mathsf E}
\newcommand{\late}{\mathsf L}
\title[Horizontal ranks in pallet loading]{Horizontal ranks in pallet loading}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}

\begin{abstract}
The two orientations of congruent rectangles can interact even
when only one more tile separates a construction from the area
bound. We consider a family of such instances with a remaining
question at a single pallet height. We follow horizontal tiles
by their order from the left. At certain rows a rank must cross
a large part of the pallet. Successive crossings force advances
on alternate sides of this rank, giving a necessary arithmetic
test. A second obstruction uses the order of the vertical tiles.
For the family with five backward moves and the smallest eligible
long tile side, these arguments and an explicit construction
determine the exact optimum. With four backward moves the
construction settles the question for every eligible long side.
The certificates have linear bit length and support polynomial
bit-time verification and individual tile access.
\end{abstract}
\maketitle

\section{The height left undecided}

Take five positive integers in binary. They specify the sides of
a rectangular pallet, the sides of a rectangular tile and a request
for a number of copies. Translations may be real, each copy
may be turned through a right angle, and interiors must be disjoint.
The sides of the tiles are parallel to those of the pallet.
Problem 55 of the Open Problems Project asks for the complexity
of this decision \cite{TOPP,Marenco}. The results below concern
restricted instances.

Divide all lengths by the greatest common divisor of the tile
sides, rounding the pallet lengths down. One may now work with
integer coordinates. Indeed, after division, rounding the
coordinates of all lower left corners down preserves containment
and every separation inequality, since each tile length is integral.
Conversely one may scale a solution back up. Use half-open
rectangles. The smaller normalized tile side is \(a\).
All parameters below are integers. Consider
\begin{align}
 &a\ge 2,\quad b=da+1,\quad d\ge1,\qquad
 W=(a+s)b,\quad H=(l a+t)b,\quad l\ge1,\label{setup}\\
 &0<s,t\le a-2,\qquad st=ma+1,\qquad m\ge2.\label{prod}
\end{align}
The tile sides are \(a,b\), the pallet sides \(W,H\). Write
\[
 u=a-t,\quad M=m+1,\quad w=s-M,\quad
 N=\fl{WH/(ab)}.
\]
The area bound \(N\) leaves \(b\) unit squares empty.
A period is \(ab\). Increasing \(l\) by one adds a strip
that can be tiled exactly, so attainment of \(N\) persists.
We use the results of \cite{Multiples} in the following form.

\begin{proposition}[{\cite[Theorems 1.1, 1.2 and 1.4]{Multiples}}]\label{prior}
The optimum is \(N-1\) or \(N\).
If \(l\ge m\) and \(d\ge m\), it is \(N\).
Otherwise attainment requires \(l\ge u\) and \(d\ge u-1\).
If \(m\ge u,\ d\ge u-1,\ l\ge u+1\), the bound is attained.
\end{proposition}

If \(m<u\), the second necessary pair already implies the
first sufficient pair. In particular the only remaining case has
\begin{equation}\label{front}
 l=u,\qquad m\ge u,\qquad d\ge u-1,\qquad
 \min(l,d)<m .
\end{equation}
The cases \(u=2,3\) were settled in \cite{Multiples}.
We have
\begin{equation}\label{identity}
 su=(w+1)a-1,\quad 0\le w\le u-2,\qquad
 uM=(w+1)t+u-1.
\end{equation}
Here \(s\le a-2\) and \(u\ge2\) give the upper bound on \(w\).

\begin{theorem}\label{main}
Under \eqref{setup}--\eqref{front} the following hold.
\begin{enumerate}
\item For \(u=4\) the optimum is \(N\).
\item For \(u=5\) and \(d=4\) the optimum is \(N\)
except when \(a=5g+4,\ s=4g+3\) with \(g\ge6\).
In these exceptions it is \(N-1\).
\end{enumerate}
\end{theorem}

\begin{example}\label{examples}
For \(a=15,b=46,s=t=11,l=4\) the new packing
attains 5661 on the \(1196\times3266\) pallet.
For \(u=5,d=4\), the transition in the second part
occurs between \(g=5\) and \(g=6\).
\end{example}

Our general necessary test is the following.
\begin{theorem}\label{rank}
Assume \eqref{setup}--\eqref{front}, with \(d=u-1\). Put
\[
 \beta=2M-a+1,\quad F=\ce{(u-1)/2},\quad G=\fl{(u-1)/2}.
\]
If \(N\) tiles fit and \(\beta>0\), then
\begin{equation}\label{ranktest}
 w\ \ge\ \ce{\frac{F\beta}{a-2F}}+
           \ce{\frac{G\beta}{a-2G}} .
\end{equation}
\end{theorem}

Both denominators are positive since \(2F\le u<a\).
The dependence on the two ceilings is important. For
\(u=5,w=3\), for example, each term must be at most one.
Section~\ref{carry} gives a sufficient test using a different
distribution of the vertical tiles. The two tests apply to
unbounded parameters.

\subsection*{Antecedents}
Modular bounds and constructions for large pallets go back at
least to Barnes \cite{Barnes}. The use of lists of lengths
on a line and of patterns built out of grids is classical
\cite{Minimum,Martins}. We use the one-period result
\cite{Change} through Proposition~\ref{prior}.
The signed counts, the three-move obstruction and the
alternating construction used as starting points here are
from \cite{Multiples}. The additional information in the
proof below is the ordered list of start phases across a row.
Following a fixed rank yields two separate inequalities,
one on each side. The construction moves some vertical tiles
from the supply for one side to that for the other.

\section{Rows and ranks}\label{rowsec}

For Sections~\ref{rowsec}--\ref{edgecase} assume
\eqref{setup}--\eqref{front}, \(d=u-1\), and a packing of
\(N\) tiles. A horizontal tile has width \(b\), a vertical one
width \(a\). A phase is a height modulo \(a\).
In citations to \cite{Multiples} a sample is a residue class
modulo \(b\) of row or column coordinates, starting at zero.

\subsection*{The rows that contain vacancies}
By \cite[Lemma 3.1]{Multiples}, the \(b\) vacancies are all
on a single row sample or all on a single column sample.
The latter choice, after exchanging the axes, requires \(d\ge m\)
by \cite[Proposition 4.2]{Multiples}. Thus the vacancies are
on rows \(y_i=\rho+ib\) with \(0\le\rho<b\).
For \(\rho=0\) apply the cited results after a vertical
reflection, which takes this residue to \(b-1\). On reading
back in the original order the reflection interchanges
early and late intervals and preserves signed transfer
values in reverse order.
There is one vacancy in each column sample.
Call the rows \(y_i\) markers and let \(g_i\) be the number of vacancies
at the marker. Take \(c,f\) to be the first and last indices
with positive \(g_i\). They are distinct by equation (3) of
\cite{Multiples} and \(s,t\le a-2\).

We recall the consequences of \cite[Lemmas 6.1, 6.2
and the proof of Proposition 6.3]{Multiples}.
An open gap between consecutive markers from \(c\) through
\(f\) consists of the \(b-1\) intervening rows. Every such
gap has \(b\) vertical tiles occupying the whole gap.
Those starting at \(y_i\) are early, written \(\early\), and
those starting at \(y_i+1\) are late, written \(\late\).
There are also \(s\) horizontal tiles in every row of the gap.
The other vertical tiles start in batches of \(b\), each at
a common height. Write \(P,S\) for the numbers of batches
before and after the gaps. Then
\[
 P+f-c+S\le l a+t .
\]

There are \(s\) units of width \(b\), all initially at phase zero
and finally at phase \(t\). At \(y_i\), put \(h=y_i\bmod a\).
A signed number \(\delta_i\) of units advances from \(h\)
to \(h+1\). A negative number means movement in the reverse
direction. In an open gap the counts of these units at the
phases are precisely the counts of horizontal tiles with
those start phases on any row there. Indeed the construction
of the counts in \cite[Lemma 6.2]{Multiples} sets aside the
columns of the vertical tiles. In each remaining column the
number of preceding vertical tiles and vacancies is the
start phase modulo \(a\), since the other heights are multiples
of \(a\). The horizontal intervals in a gap are fixed, as
each component left by the vertical tiles is tiled uniquely
from its left end by intervals of length \(b\).

\begin{lemma}\label{calendar}
There are exactly \(u\) markers of negative transfer.
Their indices are \(c+j(a-1)\), \(0\le j<u\), and their
phases are \(a-1-j\). The last is \(f\). At such a marker
\(g_i=a+\delta_i\) and \(-\delta_i\ge M\).
Elsewhere \(g_i=\delta_i\). In particular \(g_i<a\)
at every marker, and \(P=S=a-1\).
\end{lemma}
\begin{proof}
The displacement \(D=\sum_i\delta_i\) in the cited lemma
is \(Z_f-Z_{c-1}\) with
\(Z_{c-1}\in\{0,a\}, Z_f\in\{1,a+1\}\), and internal
values in \([1,a]\). We have \(g_i\equiv\delta_i\bmod a\).
Follow the units individually as in the cited proposition.
Since \(D\le a+1<st\), a unit must reach \(-u\) when its
path is lifted from zero to the integers. Its successive
first visits to \(-1,\ldots,-u\) require \(u\) negative
moves. As \(|\delta_i|\le s<a\),
\[
 (u-1)a+1=b=\sum_i g_i\ge D+ua\ge (u-1)a+1 .
\]
Thus \(Z_{c-1}=a,\ Z_f=1\), and all the vacancy inequalities
are equalities. There are no other negative moves. The
endpoints, with positive vacancy counts, must both be
negative by the range of the internal \(Z_i\).
These endpoint states imply \(P,S\equiv a-1\bmod a\)
by the entrance and exit rules of the cited lemma.
The \(u-1\) spacings are positive and congruent to \(a-1\)
modulo \(a\). Their sum plus \(P+S\) is at most
\(ua+t=(u+1)(a-1)+1\), which forces all these quantities
to take their smallest possible values.
Conservation at the phases shows that the net transfers
on the first \(t\) edges of the cycle are equal, and on
the last \(u\) edges they are smaller by \(s\).
Their sum is \(1-a\), so the last \(u\) net transfers are
all \(-M\). Each of these edges has just one negative move.
\end{proof}

\subsection*{Two additional lists at the ends}
We now have a list of horizontal and vertical intervals in
each gap. We also need a lower list for the first marker
and an upper list for the last one. The lower list consists of
\(s\) horizontal intervals of phase zero and \(b\) early
intervals. To see why it can be used, recall the pure batches
from \cite[Lemma 6.2]{Multiples}. A batch advances width \(ab\)
of one label to the next label. Since \(s<a\), in the first
\(a-1\) batches the first batch selects this set of columns
and every later batch advances the same set. The label of
the last batch at its start is \(a-2\). That batch cannot
extend through the first marker. It would have to start
at \(y_c-b+1\) to miss the first open gap and would have
phase \(a-1\). Its columns have label \(a-1\) after it
ends, so any intervening horizontal tiles there end by
\(y_c\). Use its \(b\) intervals as early intervals in
the list. On the complement, horizontal tiles of phase zero
cover the first marker, which has phase \(a-1\).
Their intervals give the other entries. The reflected
argument gives a final list with \(b\) late intervals
and all \(s\) horizontal intervals at phase \(t\).
These two lists describe occupancy at the marker only.

\subsection*{Comparing two adjacent lists}
Assign horizontal intervals their ranks \(1,\ldots,s\) from
left to right in each list. Consider the lower and upper
lists at a marker of phase \(h\). Horizontal tiles at phases
other than \(h,h+1\) persist in place through that row, since
their start and end phases are neither \(h\) nor \(h+1\).
They keep their ranks. Indeed the number of horizontal intervals
to the left of any fixed interval is determined modulo \(a\)
by the length to its left, and is less than \(a\).

In the portions between fixed intervals, use two colors
for the remaining entries.
\[
\begin{array}{c|cc}
 &\text{vertical}&\text{horizontal phase}\\\hline
 \text{red}&\early&h\\
 \text{blue}&\late&h+1
\end{array}
\]
Here and below phases are read modulo \(a\).
The marker is occupied by the lower blue intervals and
the upper red intervals, with the uncovered columns vacant.
Indeed a horizontal tile just below the marker with phase
\(h+1\) ends at \(y_i+1\), and one just above with phase
\(h\) starts at \(y_i\).

Each maximal run of one color has length at least \(a\).
The upper red set is contained in the lower red set.
As \(g_i<a\), each lower red run retains a nonempty red
part, and cannot split into two red runs since the separating
blue run would cost at least \(a\) vacancies. The same argument
with the roles reversed applies to blue. The color runs
therefore correspond in order, including the end runs.
Each red-blue boundary moves into the lower red run by
some number \(v\) of vacancies. The sum of the \(v\)'s is
\(g_i\).

At a boundary with red to the left, let \(x\) be the
number of horizontal intervals before the lower boundary
minus the number before the upper boundary. Reverse the
subtraction for blue to the left. The length difference
gives \(x\equiv v\bmod a\), since \(b\equiv1\bmod a\).
As \(|x|\le s<a\), either \(x=v\) or \(x=v-a\).
Summing \(x\) over the boundaries gives the decrease
in the count of red horizontal intervals, hence \(\delta_i\).
Thus by Lemma~\ref{calendar} there is just one boundary with
\(x<0\) at each negative move, and none otherwise.

For each rank record \(+1\) if its phase changes from \(h\)
to \(h+1\), \(-1\) in the reverse case, and zero otherwise.
The record equals the sum of the signed boundary crossings
of this rank. Indeed, a boundary with prefix counts \(p_0,p_1\)
is crossed by ranks strictly above their minimum and at most
their maximum. The sign is positive from red to blue in
rank order, negative from blue to red. Summing for one rank
telescopes the color indicator. This permits cancellation
if a rank crosses several boundaries.
A rank with negative record crosses just the one negative
boundary and no other. Its two intervals are in the
corresponding pair of adjacent runs, blue below and red above.
At ordinary markers all rank records are nonnegative.

\section{Alternating directions}\label{direction}
We prove Theorem~\ref{rank}. Sum the records of a given
rank \(r\) over all markers. Starting at phase zero, it ends
at \(t\). Its total is therefore
\[
 -u+a q_r,\qquad q_r\ge0,
\]
since only the \(u\) negative moves permit a decrease.
The sum over ranks is \(1-a\), so \(\sum_r q_r=w\).
In particular at least \(s-w=M\) ranks have \(q_r=0\).
Each of these ranks moves backwards at every negative move
and never advances. Call such a rank fixed between moves.
This is true of the physical interval as well. After the
negative move of phase \(h\) its phase is \(h\), and the
intervening marker phases before the next negative move
avoid \(h-1,h\).

Choose one such rank \(p\). At a negative boundary let
\(r_0,r_1\) be the lower and upper horizontal prefix counts.
Write \(R=|r_1-r_0|=a-v\). We have \(R\ge M\), since
all ranks fixed between moves cross it. For red on the left
\(r_0<p\le r_1\). The lower interval starts at least
\((p-1-r_0)b\) to the right of the lower boundary. The
upper interval ends at least \((r_1-p)b\) to the left of
the upper boundary. Thus the rank moves left by at least
\[
 Rb+v=(dR+1)a .
\]
For blue on the left it moves right by at least this amount.
The left endpoint of rank \(p\) always belongs to
\([(p-1)b,(p-1)b+ab]\). As \(\beta>0\), we have \(2M\ge a\)
and \(2(dM+1)>b\), so the movements alternate.
Reflect horizontally to make the first move leftward.

Write \(N_R=s-p\), \(W_R=\sum_{r>p}q_r\), and
\(W_L=\sum_{r<p}q_r=w-W_R\). Use \(S_i\) for the signed
sum of the records to the right of rank \(p\) at marker \(i\).
In each list count the late and early vertical intervals
strictly to the right of rank \(p\), writing \(L\) and \(E\)
for the counts, with subscripts 0 and 1 for lower and upper
when needed.

\begin{lemma}\label{wings}
At a leftward move, with prefix count \(r_0\) as above,
\[
 L_1-L_0\ge d(p-r_0-S_i)+1\ge d(p-W_L-S_i)+1.
\]
At a rightward move,
\(E_0-E_1\ge d(p-W_L-S_i)+1\).
At an ordinary marker \(L_1-L_0=-dS_i\) and
\(E_1-E_0=dS_i\).
\end{lemma}
\begin{proof}
At a leftward move the blue width to the right of \(p\)
gains at least \(v+(p-r_0)b\). It includes the lower blue
part on the right and, in addition, the boundary vacancies
and the blue intervals of ranks \(r_0+1,\ldots,p\) in the
lower list. These all lie to the right of the upper rank \(p\).
The change in the number of blue horizontal intervals on
the right is \(S_i\), so
\[
 a(L_1-L_0)\ge (p-r_0-S_i)b+v .
\]
To round this inequality, note that \(S_i\) is
\(-(r_1-p)\) plus at most \(g_i-v\) positive crossings.
In particular \(p-r_0-S_i\ge R-(g_i-v)=a-g_i>0\).
Also \(r_0\le W_L\), since every rank up to \(r_0\) has
positive \(q_r\). This proves the first assertion.
Exchanging lower and upper lists and interchanging red
and blue preserves the signed records and turns a rightward
move into a leftward one. It gives the second assertion.
At ordinary markers rank \(p\) stays in place. On the right
all the boundary movements are positive or zero, accounting
for exactly \(S_i\) vacancies and an increase by \(S_i\)
in the horizontal blue count. Thus
\(a(L_1-L_0)=S_i-b S_i\). The total vertical count there
is unchanged.
\end{proof}

Take a leftward move \(i\) and the next rightward move
\(j\). Just after the first, the late count is at least
\(d(p-W_L-S_i)+1\). Just before the second, the early count
is at least \(d(p-W_L-S_j)+1\). Adding the two counts gives
at most \(b+d\sum_{i<k<j}S_k\) by the ordinary-marker rule.
Using \(b=da+1\) and rounding up gives
\begin{equation}\label{each}
 \sum_{k=i}^{j}S_k\ge 2(p-W_L)-a+1
       =\beta+2(W_R-N_R).
\end{equation}
There are \(F\) disjoint such intervals including their
endpoints. Other ordinary markers have \(S_k\ge0\).
The other \(u-2F\) negative moves have \(S_k\ge-N_R\).
Consequently
\[
 aW_R-uN_R\ge F\bigl(\beta+2(W_R-N_R)\bigr)-(u-2F)N_R .
\]
It follows that \((a-2F)W_R\ge F\beta\).
The left side of the chosen rank gives
\((a-2G)W_L\ge G\beta\) in the same way. This proves
\eqref{ranktest}.

\section{The equality case with five moves}\label{edgecase}

Take \(u=5,d=4,w=3\). By \eqref{identity},
\[
 a=5g+4,\quad s=4g+3,\quad t=5g-1,\quad M=4g,\qquad g\ge2 .
\]
Here \(F=G=2\), \(\beta=3g-3\).
For \(g\ge7\), \eqref{ranktest} fails since
\(2\beta>5g=a-4\). The case \(g=6\) gives equality
in one of the two separate inequalities. We prove that it
too is impossible.

\begin{proposition}\label{six}
On the pallet of \eqref{setup} with
\(a=34,\ b=137,\ s=27,\ t=29,\ l=5\),
\(N\) tiles do not fit.
\end{proposition}
\begin{proof}
Suppose they fit. Number the five negative moves \(0,\ldots,4\).
Use the notation of Section~\ref{direction} and let \(S(j)\)
denote the sum on the right at negative move \(j\).
There is a rank with \(q_r=0\), and the positive \(q_r\)'s
on its two sides sum to three. Each side contributes at least
one. We may take the side of weight one to be the right,
and the first movement to be leftward. Indeed a horizontal
reflection exchanges the sides, and a vertical reflection
reverses the list of positions, preserving the signed records
in reverse order. Since there are five movements the latter
reflection switches the first direction.

In fact we may use \(p=26\), the last rank fixed between
moves, with \(N_R=W_R=1\).
To see this, the sum one on the right is carried by a single
rank. If another rank with \(q_r=0\) lay farther right,
applying the same bound on its right would give \(0\ge30\).
Thus the rank with weight one is the last rank. Moving \(p\)
right to rank 26 retains the stated directions because all
ranks of weight zero cross the same negative boundary at
each move. The assertion that rank 26 has weight zero follows
also from the sum one to the right of the original choice.

\subsection*{Consequences of equality}
The total displacement on the right is \(34-5=29\).
Equation \eqref{each} requires at least 15 on each of the
two closed intervals from moves 0 to 1 and from moves 2
to 3. Hence both sums are 15, \(S(4)=-1\), and no
other ordinary marker advances rank 27.

In each of the two intervals the last rank cannot move
backwards at either endpoint. If it did, its phase in
the adjacent gap would be the phase of rank \(p\), and
would remain fixed throughout the interval between the two
moves. This would preclude a sum of 15. In fact
\[
 S(0)=S(1)=S(2)=S(3)=0.
\]
At move 0 no rank can advance from phase 33, and phase
32 at move 1 cannot yet have been reached from phase zero
using at most 15 advances. At move 2 the last rank has
phase 15, different from 31. Advancing from phase 30 at
move 3 would require a total of 31 advances, one too many.
Thus rank 27 advances 15 times strictly inside each interval.

Here \(p-W_L=24\). Consequently the lower bounds of
Lemma~\ref{wings} are \(4\cdot24+1=97\) both on the
late count gained at moves 0 and 2 and on the early count
lost at moves 1 and 3. In each of the two intervals,
immediately after its first move there are at most
\(137-97=40\) early intervals on the right and at least
\(97-4\cdot15=37\). Immediately after move 1 there are at
most \(40+60-97=3\) early intervals there. This bound still
holds immediately before move 2, by the zero ordinary
advances in between.

\subsection*{The first vertical interval on the right}
At move 2 the number of early intervals on the right
therefore increases by at least 34. The last rank is
fixed through this marker. On its right as well as in
the space between it and rank \(p\), any new early interval
outside the red run containing the upper \(p\) must lie
in old early positions to the right of the lower \(p\).
Indeed the adjacent old blue run at the negative boundary
contains the lower \(p\), and all later red runs contain
only early intervals because the only horizontal rank to
the right is fixed. The upper red runs are subsets of
the corresponding lower red runs. Thus some early interval
on the right lies in the upper red run of \(p\), and the
first vertical interval to its right is early.

This property persists at all ordinary markers before move 3.
In the list of vertical intervals alone, on the right,
no early interval can acquire a preceding late interval
if there was none before. To verify this, in each red run
the loss of horizontal intervals is the sum of the adjacent
boundary vacancies, say \(z\). Its length decreases by \(z\),
so its number of early intervals increases by \(dz\).
In each blue run the late count decreases by the analogous
amount. The order of runs, including the fixed horizontal
intervals, is preserved. Hence the first vertical interval
is still early just below move 3.

At move 3 the lower \(p\) is blue, and the last rank
has phase 30 and is red. The lower blue run containing
\(p\) ends exactly at its right endpoint, since the first
vertical interval to the right is early. The boundary
there is the negative boundary. The upper \(p\) is in
the adjacent red run to its right. All the lower late
intervals on the right thus remain in blue runs to the
right of the upper \(p\). There are no blue horizontal
intervals there in either list. In particular the late
count on the right cannot decrease at this move.

Immediately after move 2 that count was at least 97.
It drops by 60 before move 3, so at least 37 late
intervals remain on the right after move 3. No further
advance there is possible before move 4. But at move 4
all the ranks fixed between moves and also rank 27 move
backwards. There are at least \(M+1=25\) such ranks.
None can advance, since the final phases are all 29.
The new list is all late in its vertical part, so the
increase in the number of late intervals, over the
entire width, is at least \(4\cdot25+1=101\). Indeed
a backward transfer of net size \(r\) takes away \(rb\)
of blue horizontal width and adds \(a-r\) vacancies to
the total blue width. Hence at most \(137-101=36\)
late intervals could remain before move 4. This is a
contradiction.
\end{proof}

\section{Sharing the first supply}\label{carry}
We return to \eqref{setup}--\eqref{prod}, allowing
\[
 u\ge4,\qquad m\ge u,\qquad l\ge u,\qquad d\ge u-1 .
\]
It suffices to build the layout at \(l=u\), since additional
full strips can be tiled independently.
The two groups which advance in phase will have sizes
\(f_0,f_1\) from right to left, with \(f_0+f_1=w\).
A group of size zero is omitted. The third group has
\(M\) horizontal intervals and moves backwards in phase.
Set
\[
 n_0=dM+1,\quad D=d-u+1,\quad J=n_0+D,\quad
 E_*=b-n_0,\qquad c_r=df_r\quad(r=0,1).
\]
The key identity, from \eqref{identity}, is
\begin{equation}\label{identity2}
 u n_0+D=b+dwt .
\end{equation}
The numbers \(n_0,J\) are at most \(b\) since
\(D\le d\) and \(M\le a-2\).

\subsection*{An arithmetic test}
In the alternating construction of \cite[Section 8]{Multiples}
the first backward move supplies \(J\) late vertical positions
to the right. We reserve \(z\) of these for the left.
Choose an integer \(0\le q\le t\), taking zero if \(f_0=0\).
Write
\[
 x=c_0q,\qquad z=J-x,\qquad 0\le z\le E_* .
\]
Number the \(u\) backward moves from 0 to \(u-1\).
The supplies \(s_j\) to side \(j\bmod2\) are now
\[
 s_0=x,\qquad s_1=n_0+z,\qquad s_j=n_0\quad(j\ge2).
\]
Write \(Q_r(j)\) for the sum of the supplies on side \(r\)
strictly before move \(j\). For \(j\ge2\) these are
\[
 Q_0(j)=x+\fl{(j-1)/2} n_0,\qquad
 Q_1(j)=J-x+\fl{j/2}n_0.
\]
Use
\[
 p_r(j)=\min\bigl(t,\fl{Q_r(j)/c_r}\bigr),\qquad
 b_r(j)=Q_r(j)-c_r p_r(j).
\]
When \(c_r=0\), take \(p_r(j)=0\). We require
\begin{align}
 Q_r(u-1)&\ge c_r t\qquad(r=0,1),\label{finish}\\
 b_0(j)+b_1(j)&\le E_*\qquad(2\le j\le u-2).\label{room}
\end{align}

\begin{lemma}\label{few}
For fixed \(f_0,f_1\), existence of \(q\) satisfying the test
can be decided with a constant number of integer arithmetic
operations, including division with remainder. Only the last
index of each parity in \eqref{room} needs to be checked.
\end{lemma}
\begin{proof}
Call a side finished if \(Q_r(j)\ge c_rt\). When both are
unfinished, \(b_0(j)+b_1(j)<dw\le E_*\).
When at least one is finished and the index increases by two,
that side adds \(n_0\) to its residue \(b_r\). The other
residue can decrease by less than \(n_0\), since if unfinished
it is less than \(c_{1-r}\le dw<n_0\) by \(w\le u-2<M\).
This proves the second assertion.

For a retained \(j\), put \(T=Q_0(j)+Q_1(j)-E_*\),
independent of \(x\). Equation \eqref{room} is equivalent to
\[
 c_r p_r(j)\ge T-c_{1-r}t\qquad(r=0,1).
\]
Indeed these inequalities are necessary, and sufficient if
either side is finished, while \eqref{room} holds anyway when
both are unfinished. Here \(T\le dwt\), by \eqref{identity2}
and \(j\le u-2\). Thus if the right side \(y\) is positive,
the inequality becomes \(Q_r(j)\ge c_r\ce{y/c_r}\);
it cannot have positive right side and \(c_r=0\).
All the tests on \(x\) are now interval bounds.
Intersect them with \([0,c_0t]\) and choose the smallest
multiple of \(c_0\) in the interval, or test zero when \(c_0=0\).
\end{proof}

\begin{proposition}\label{construct}
Whenever the arithmetic test succeeds, \(N\) tiles fit.
\end{proposition}
\begin{proof}
We give the gap lists of an actual packing.
The notation \(\early^r,\late^r\) means a run of \(r\)
early or late vertical tiles of width \(a\) each. Use the
markers
\[
 Y_i=(a-1+i)b,\qquad 0\le i\le I=(u-1)(a-1).
\]
The moves are at indices \(j(a-1)\) and have phases
\(a-1-j\). Denote the middle group by \(A\) and the
left and right groups by \(C,R\) respectively.
Each horizontal group of \(p\) columns has width \(pb\).
We use the following rules of \cite[Lemma 8.1]{Multiples}
and their reflections.
At a marker of phase \(h\), a group of phase \(h\) may
cross early tiles freely, and one of phase \(h+1\) may cross
late tiles freely, using common end and restart heights.
For a group \(B\) of \(p\) columns and \(c\ge0\),
\[
 \begin{array}{lll}
 B\early^c\late^{dp}\ \to\ \early^{c+dp} B&
 \text{from }h\text{ to }h+1& p\text{ vacancies},\\
 \early^{c+r} B\ \to\ B\early^c\late^r&
 \text{from }h+1\text{ to }h& ra-pb\text{ vacancies},
 \end{array}
\]
where \(r\ge dp+1\) in the second rule.
These rules check the occupied intervals at the marker itself.
The rest of a horizontal group is filled by tiles of height
\(a\), since its end and restart heights between successive
changes differ by a positive multiple of \(a\).

\subsection*{First two moves}
Begin with
\[
 C\early^J A R\early^{b-J}
\]
with the three horizontal groups starting at height zero
and \(a-1\) rows of vertical tiles below \(Y_0\).
Move \(A\) left across \(J\) early positions and let \(R\)
cross \(x\) of the new late positions, using the common
restart at \(Y_0+1\). The result is
\[
 C A\late^z R\late^x\early^{b-J}.
\]
At markers \(1,\ldots,q\) advance \(R\) to the right.
After \(i\) of these advances we have
\[
 C A\late^z\early^{i c_0}R\late^{x-i c_0}\early^{b-J}.
\]
At \(q+1\le a-2\) the phase is \(q\), so \(R\)
can move freely over the early tail. This leaves
\[
 C A\late^z\early^{b-z}R .
\]
It is unchanged up to the second move. At that move
the incoming \(A\) and the \(z\) adjacent late positions
end one row above the marker. Their union can be used
in either order in the marker-row comparison. We may thus
move \(A\) right using \(n_0\) of the \(b-z\) early positions,
leaving
\begin{equation}\label{transfer}
 C\late^{n_0+z}\early^{b-z-n_0}A R.
\end{equation}
All three horizontal groups keep their widths.
Figure~\ref{fig:second} illustrates the exchange.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.606pt,y=1pt,font=\footnotesize]
\definecolor{darkrank}{RGB}{30,73,104}
\definecolor{lightblue}{RGB}{206,226,235}
\definecolor{redrank}{RGB}{249,221,200}
\definecolor{goldrank}{RGB}{255,183,38}
\foreach \y in {0,60}{
 \foreach \x in {0,612}{
  \draw[fill=black!7] (\x,\y) rectangle ++(34,22);
 }
 \node at (17,\y+11) {\(C\)};
 \node at (629,\y+11) {\(R\)};
}
\draw[fill=lightblue] (34,0) rectangle (238,22);
\draw[fill=lightblue] (238,0) rectangle (381,22);
\draw[fill=redrank] (381,0) rectangle (612,22);
\draw[fill=lightblue] (34,60) rectangle (386,82);
\draw[fill=redrank] (386,60) rectangle (408,82);
\draw[fill=redrank] (408,60) rectangle (612,82);
\foreach \x in {68,102,...,204} {\draw[black!50] (\x,0) -- ++(0,22);}
\foreach \x in {442,476,...,578} {\draw[black!50] (\x,60) -- ++(0,22);}
\foreach \x in {249,260,...,370} {\draw[black!30] (\x,0) -- ++(0,22);}
\foreach \x in {392,403,...,601} {\draw[black!30] (\x,0) -- ++(0,22);}
\foreach \x in {45,56,...,375} {\draw[black!30] (\x,60) -- ++(0,22);}
\draw[black!40] (397,60) -- (397,82);
\draw[thick,darkrank] (102,0) rectangle (136,22);
\draw[thick,darkrank] (476,60) rectangle (510,82);
\node[fill=lightblue,inner sep=1.5pt] at (309,11) {\(\late^{13}\)};
\node[fill=redrank,inner sep=1.5pt] at (496,11) {\(\early^{21}\)};
\node[fill=lightblue,inner sep=1.5pt] at (210,71) {\(\late^{32}\)};
\draw[darkrank,thick,->] (119,24) -- (119,41) -- (493,41) -- (493,58);
\node[above,darkrank] at (286,41) {Rank 4 moves 374 units};
\draw[densely dashed] (381,22) -- (381,33) node[left] {\(381\)};
\draw[densely dashed] (386,60) -- (386,49) node[right] {\(386\)};
\draw[fill=goldrank,draw=none] (381,22) rectangle (386,40);
\node[below] at (136,-1) {Before};
\node[above] at (510,83) {After};
\end{tikzpicture}
\caption{The second backward move on the \(646\times1734\)
pallet, with \(a=11,b=34,q=2\). The lower blue and upper
red runs leave five vacancies, from 381 up to 386. The
boundary changes from seven preceding horizontal intervals
to one. The six crossing ranks move together. The two outer
intervals persist.}
\label{fig:second}
\end{figure}

\subsection*{Remaining advances}
Here are details of the alternating rule to verify that
\eqref{transfer} works with these new supplies.
For \(1\le j\le u-2\) reflect the list for odd \(j\).
In these local coordinates the group on the right, denoted
by \(R'\), has index \(r=j\bmod2\).
The group on the left is \(C'\). Put
\[
 h=b_r(j),\quad h'=b_{1-r}(j),\quad
 v=b-h-h'-s_j,\quad p=p_r(j).
\]
We have \(v\ge0\), by \(z\le E_*\) if \(j=1\)
and \eqref{room} otherwise. Immediately after move \(j\)
the list is
\[
 \late^{h'}C'A\early^v\late^{s_j}R'\late^h ,
\]
first by \eqref{transfer}. At offset \(j+p\) from this
move the phase is \(p-1\), so move \(R'\) left across
the new late positions. At offsets \(j+p+1\) through
\(j+p_r(j+1)\), advance it to the right. The last offset
is at most \(j+t\le a-2\). These advances use
\[
 \lambda=c_r\bigl(p_r(j+1)-p\bigr)\le h+s_j .
\]
The resulting list is
\[
 \late^{h'}C'A\early^{v+\lambda}R'\late^{h+s_j-\lambda}.
\]
Keep this list until the next backward move. The final
exponent is \(b_r(j+1)\). If \(j+1\le u-2\), reflect
to the next local coordinates and apply the second rule
to \(A\) with \(r\) in that rule equal to \(n_0\).
Condition \eqref{room} at \(j+1\) gives enough early
positions. This proves the displayed description by induction.

After these advances both nonempty forward groups have
phase \(t\) by \eqref{finish}. The total late count is
\(b-n_0\) by \eqref{identity2}, so \(v+\lambda=n_0\).
Use the entire early run for the last move, taking \(A\)
to phase \(t\). All vertical positions are now late.
Use \(a-1\) further rows of vertical tiles starting at
\(Y_I+1\). Finish all columns at
\[
 H_0=Y_I+1+(a-1)b=(ua+t)b-(b-1)
\]
and place \(d\) full horizontal rows above them.
The backward moves leave \(a(u n_0+D)-uMb\) vacancies
altogether, and the advances leave \(wt\). The sum is
\(b\) by \eqref{identity} and \eqref{identity2}.
All steps are valid also with an absent forward group,
since the corresponding shifts and advances have zero width.
\end{proof}

\section{Proof of Theorem~\ref{main}}

Here the first arithmetic test from the previous paper,
\cite[equation (8)]{Multiples}, is useful when \(w=0\) or
when \(u=5,w=2\). For \(w=0\) there are no forward advances.
For \(u=5,w=2\) the test requires \(2n_0+D\ge dt\),
which follows from \(5M=3t+4\).

\subsection*{Four moves}
When \(u=4\), \eqref{identity} gives either \(w=0\) or
\(w=2\), since \(4s+1\) is odd. For \(w=2\) write
\[
 a=4g+3,\quad s=3g+2,\quad t=4g-1,\quad M=3g.
\]
We have \(g\ge2\) by \(m\ge4\).
Take \(f_0=f_1=1\) and \(q=2g-2\). Then
\(z=d(g+3)-2=E_*-2\).
The supplies before the last move are
\(dq+n_0\) and \(n_0+z\), exceeding \(dt\) by
\(d(g-1)+1\) and \(4d-1\), respectively.
The only check in \eqref{room} is at \(j=2\),
with residues 0 and \(4d-1\le E_*\).
Proposition~\ref{construct} gives the result.

\subsection*{Five moves}
Besides \(w=0,2\), this leaves \(w=1,3\).
If \(w=1\), take \(f_0=0,f_1=1,q=0\).
Now \(z=J\), and \(5M=2t+4\) gives \(J\le E_*\)
and \(n_0+d\le E_*\).
The supply \(3n_0+D\) to the left exceeds \(dt\).
At \(j=2,3\) the unused amount on the right is at most
\(n_0\). If the left is unfinished, it has fewer than
\(d\) unused positions. If finished, the total unused is
\(b-(u-j)n_0\le E_*\). This proves the claim for \(w=1\).

For \(w=3\) use the parameters of Section~\ref{edgecase}.
Take \(2\le g\le5\), \(f_0=1,f_1=2,q=3g-3\).
In fact the construction works for every \(d\ge4\) here.
We have \(E_*=d(g+4)\), \(z=E_*-3\).
The amounts \(Q_0(4)-dt\) and \(Q_1(4)-2dt\) are
\(d(2g-2)+1\) and \(d(6-g)-1\), both nonnegative.
At \(j=2\) the right residue is zero.
At \(j=3\) it is \(d(2g-2)+1\).
The left residue at both indices is the remainder of
\(ad-2\) modulo \(2d\), which is \(2d-2\) for even \(g\)
and \(d-2\) for odd \(g\). Substitution gives \eqref{room}
in all four cases. The negative decisions for \(d=4,\ g\ge6\)
are precisely those of Section~\ref{edgecase}. This completes
the proof.

\begin{example}
With \(d=4\) and \(w=3\), at \(g=5\) the board
\(6084\times19773\) holds 35455 tiles of size \(29\times117\).
At \(g=6\) the upper count 48913 for \(34\times137\) tiles
on \(8357\times27263\) fails by one. Thus the latter optimum
is 48912.
\end{example}

\subsection*{Unbounded numbers of moves}
The exclusion also gives an exact family with unbounded
\(u\).

\begin{corollary}\label{odd}
For \(u=2h+1\ge5\), take
\[
 g>h(u-2),\qquad a=(g+1)u-1,\qquad d=u-1,\qquad
 s=a-(g+1),\qquad t=a-u .
\]
Then \(l=u+1\) is the first positive \(l\) for which
the area bound is attained.
\end{corollary}
\begin{proof}
Here \(M=g(u-1)\), \(w=u-2\) and
\(\beta=(u-2)(g-1)\). Equations \eqref{setup} and
\eqref{prod} hold with \(m=M-1>u\).
For \(l=u\), each ceiling in \eqref{ranktest} is
\(\ce{h(u-2)(g-1)/(ug)}\), at least \(h\) by the
strict inequality on \(g\). This contradicts \(w=2h-1\).
Proposition~\ref{prior} gives the remaining heights.
\end{proof}

For instance \(h=2^r,\ g=h(u-2)+1\), at \(l=u,u+1\),
gives examples in which both wall lengths, both tile sides
and the number of moves grow exponentially with the total
input bit length, taking \(N\) as the request.
\section{A packing by substitution}\label{gridsec}

The four-move case with \(w=2\) also has a short certificate
without marker lists. Use ordinary rectangular grids and
one additional kind of rectangle \(\mathsf{S}(r)\).
For \(r\ge1\) its width, height and count are
\[
 rda+b,\qquad rb+da,\qquad d(r+1)^2 .
\]
To realize it, at each \(i=0,\ldots,r\) use \(id\)
vertical tiles side by side from \((0,ib-1)\), a column of
\(d\) horizontal tiles from \((ida,ib)\), and \((r-i)d\)
vertical tiles side by side from \((ida+b,ib)\). Omit
empty grids. At each join the separation is \(b-da=1\);
there are \(r\) vacant cells. A tile is indexed by division
first into groups of \(d(r+1)\), then within the indicated
grids. Equivalently, this is the cyclic array of
\cite[Section 9]{Uniform}, with the names of the tile sides
interchanged. Use \(R=r,T=1,N=M=b,D=C_0=da\) in that
notation, put the one last in the period, and reflect in a
vertical line. The one in row \(i\) then has column \(i\).
In the present construction it is the placement of these
arrays among the ordinary grids that matters.

\begin{proposition}\label{boxes}
At \(u=l=4,\ w=2,\ m\ge4,\ d\ge3\), one may attain
\(N\) by 21 ordinary grids and three rectangles of the
above kind.
\end{proposition}
\begin{proof}
Use \(a=4g+3,\ s=3g+2,\ t=4g-1,\ M=3g\) and
\(q=2g-2\) from the proof of Theorem~\ref{main}.
Retain \(n_0,J,z\) from Section~\ref{carry} and put
\begin{align*}
 r&=a-1,&Y&=rb,&v&=d(g-1)+1,&K&=4d-1,\\
 P&=(M+1)b,&X&=P+za,&Z&=P+(K+v)a,&V&=3Y+(q+2)b+1,\\
 c&=rd+1,&h&=(2a-1)d+2,&T&=t-q .
\end{align*}
Use Table~\ref{parts}. Each grid starts at \((x,y)\).
The two sizes of a grid are its numbers of columns and
rows. A single size gives the argument of \(\mathsf S\).

\begin{table}[tb]
\caption{A four-move packing. Horizontal and vertical grids
are denoted by \(\hor,\ver\), respectively.}
\label{parts}
\centering
\small
\begin{tabular}{c l l l}
\hline
Kind & \(x\) & \(y\) & Size\\\hline
\(\hor\)&\(0\)&\(0\)&\(1,h\)\\
\(\ver\)&\(b\)&\(0\)&\(J,r\)\\
\(\hor\)&\(b+Ja\)&\(0\)&\(M+1,c\)\\
\(\ver\)&\(sb+Ja\)&\(0\)&\(b-J,a+q\)\\
\(\hor\)&\(b\)&\(Y\)&\(M,c\)\\
\(\ver\)&\(P\)&\(Y+1\)&\(z,r\)\\
\(\mathsf S\)&\(X\)&\(Y+1\)&\(q\)\\
\(\ver\)&\(X\)&\(Y+(q+1)b\)&\(n_0+2,T+2\)\\
\(\hor\)&\(ab+P\)&\(Y+(q+1)b\)&\(1,h\)\\
\(\ver\)&\(b\)&\(2Y+1\)&\(n_0+z,1\)\\
\(\ver\)&\(b+(n_0+z)a\)&\(2Y\)&\(2,r\)\\
\(\hor\)&\(b+ab\)&\(2Y\)&\(M,c\)\\
\(\ver\)&\(0\)&\(2Y+b+1\)&\(K,3r-1\)\\
\(\mathsf S\)&\(Ka\)&\(2Y+b+1\)&\(t\)\\
\(\hor\)&\(Ka\)&\(2Y+(t+2)b\)&\(1,h\)\\
\(\ver\)&\(Ka+b\)&\(2Y+(t+2)b\)&\(td,1\)\\
\(\hor\)&\(Ka+b\)&\(3Y\)&\(M,c\)\\
\(\ver\)&\(Ka+P\)&\(3Y\)&\(v,r\)\\
\(\ver\)&\(Z\)&\(3Y+1\)&\(n_0,q+2\)\\
\(\mathsf S\)&\(Z\)&\(V\)&\(T\)\\
\(\ver\)&\(Z+b+Tda\)&\(V\)&\(v,2r-q-2\)\\
\(\ver\)&\(Ka+b\)&\(4Y+1\)&\(n_0,r\)\\
\(\hor\)&\((K+n_0)a+b\)&\(4Y\)&\(M+1,c\)\\
\(\hor\)&\(0\)&\(5Y+1\)&\(a+s,d\)\\\hline
\end{tabular}
\end{table}

Here is a finite algebraic check of containment and separation.
The horizontal coordinates of the vertical edges, in order, are
\begin{gather*}
 0,\ b,\ Ka,\ Ka+b,\ P,\ b+Ja,\ Ka+P,\ (K+n_0)a+b,\\
 X,\ b+(n_0+z)a,\ Z,\ b+ab,\ sb+Ja,\ Z+b+Tda,\ ab+P,\ W .
\end{gather*}
The vertical coordinates of the horizontal edges are
\begin{gather*}
 0,\ Y,\ Y+1,\ Y+(q+1)b,\ 2Y,\ 2Y+1,\ 2Y+b+1,\\
 2Y+(t+2)b,\ 3Y,\ 3Y+1,\ V,\ 4Y,\ 4Y+1,\ 5Y+1,\ H .
\end{gather*}
For an explicit check, substitute \(g=p+2,d=j+3\).
Every consecutive difference has nonnegative coefficients
in \(1,p,p^2,j,pj,p^2j\). Number both lists from zero.
Between successive heights the occupied horizontal index
intervals are obtained by cutting \([0,15]\) at the following
interior indices, listed from the bottom up. The half-open
intervals in the last column are left empty.
\begin{center}
\small
\begin{tabular}{r l l}
Lower height index&Interior cuts&Omitted interval\\\hline
0&\(1,5,12\)&none\\
1&\(1,4,5,12\)&\([4,5)\)\\
2&\(1,4,8,12\)&none\\
3&\(1,4,8,14\)&none\\
4&\(1,4,8,9,11,14\)&\([8,9)\)\\
5&\(1,9,11,14\)&none\\
6&\(2,9,11,14\)&none\\
7&\(2,3,9,11,14\)&none\\
8&\(2,3,6,10,11,14\)&\([10,11)\)\\
9&\(2,3,6,10,14\)&none\\
10&\(2,3,6,10,13\)&none\\
11&\(2,3,6,7,13\)&\([6,7)\)\\
12&\(2,3,7,13\)&none\\
13&none&none\\
\end{tabular}
\end{center}
Thus the 24 bounding rectangles are inside and disjoint.
The omitted widths are \(Ja-Mb\) and three copies of
\(n_0a-Mb\), each for one row. The three substitutions
add \(q+t+T=2t\) vacancies. The total is
\(4(a-M)+(d-3)a+2t=b\).
\end{proof}

\section{Certificates and scope}

A certificate for a positive answer uses the normalized
parameters, a choice of construction and the order of the
axes. For Proposition~\ref{construct} one can fix
\(f_0=\fl{w/2}\), \(f_1=w-f_0\), as in the proof of
Theorem~\ref{main}, and use Lemma~\ref{few} to select \(q\).
The verifier recomputes the parameters and the tests from
the input. It accepts only the prescribed record and
only if the constructed count is at least the requested
number. If necessary take a prefix. The records for \(N-1\)
and for the other previously decided cases are those
of \cite{Multiples}. Thus all the constructions checked
this way are sound. Whenever the stated bounds coincide
every feasible request has a certificate, since one optimum
has the indicated construction. This makes no assumption
that a supplied arbitrary layout can be compressed.

\subsection*{Why one split suffices}
The fixed sizes above lose no positive answer supplied by
the arithmetic test, when combined with the earlier
construction. Indeed \(M\ge u+1\) and
\(uM\le(u-1)(t+1)\) imply \(t\ge u+2\).
Also \(E_*=d(a-M)\le d(t-1)\).
For even \(u\), equation \eqref{identity} makes \(w\)
even. From \(x,z\le J\), both \(Q_r(u-1)\) are at most
\[
 (u/2)n_0+D=(dwt+b+D)/2<(w+2)dt/2 .
\]
Thus \eqref{finish} forces equal group sizes.
For odd \(u\), using \(x\le J\) and \(z\le E_*\), we obtain
\begin{align*}
 Q_0(u-1)&\le (dwt+E_*+D)/2<(w+1)dt/2,\\
 Q_1(u-1)&\le (dwt+3E_*-D)/2<(w+3)dt/2 .
\end{align*}
For odd \(w\) this forces the stated split. For even
\(w\) the earlier test \cite[equation (8)]{Multiples}
already succeeds, since \(((u-1)/2)n_0+D\ge dwt/2\).

For input length \(L\) all the integers in the record,
the sums, products, quotients and indices used in these
tests have \(O(L)\) bits. Only constantly many arithmetic
operations are needed for the additional decisions and
for checking the new record. In particular the verifier
does not generate the gap lists. It takes polynomial bit
time, even in Corollary~\ref{odd}.

\subsection*{Individual tile access}
A list at any marker of the new construction can be found
by direct arithmetic. Divide the index by \(a-1\) and use
the quotient to find the backward move and the remainder
to count the advances since that move, clipped at the
available supply. The first segment instead uses the
three explicit lists depending on \(q\). The vertical
tiles come first, in groups of \(b\), using the same
number of columns in the prefix, in every gap and in
each row of the suffix. Division finds the group and
the index within it. Sum the widths of preceding runs
to obtain the horizontal coordinate.

For the horizontal tiles in a given group, each of its
columns has \((H_0-t)/a\) tiles for a forward group or
\((H_0+u)/a\) for the backward group. As in
\cite[Section 9]{Multiples}, the number of starts
strictly below \(Y_i\) in one such column is
\(\ce{(Y_i-\sigma)/a}\) using its signed shift
\(\sigma\) immediately before the marker. A forward move
adds one to the shift, a backward move subtracts one,
and a change of horizontal position without a phase
change preserves it. For a zero-based row index \(r\)
in the group, binary search for the last marker with this
count at most \(r\). Its list after the marker gives
the horizontal position and the updated shift \(\sigma'\),
so the bottom is \(ra+\sigma'\). Use the initial list
and shift zero if there is no such marker.
The final strips are ordinary grids. This gives polynomial
bit-time access to any requested tile, with the original
units recovered by scaling and any exchange of axes undone.

\subsection*{Remaining questions}
The rank argument used the tight vacancy cost at \(d=u-1\).
With larger \(d\), some markers may have at least \(a\)
vacancies and a whole run may disappear. Also, with several
exceptional samples, a single pair of consecutive lists
need not describe all the intervening starts. Neither the
general height question nor unrestricted NP membership
is settled here.

\end{document}